\documentclass[preprint,nopreprintline,12pt]{elsarticle}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,73,114}
\usepackage[unicode,bookmarksnumbered,colorlinks=true]{hyperref}
\hypersetup{
  pdftitle={A Poincar\'e inequality on the based loop space of a round sphere},
  pdfauthor={Haitian Liang},
  pdfsubject={Brownian bridges and the spectral gap of the Ornstein--Uhlenbeck form},
  pdfkeywords={Brownian bridge, based loop space, Poincar\'e inequality,
    Ornstein--Uhlenbeck operator, stochastic parallel translation}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\newcommand{\cE}{\mathcal E}

\newcommand{\cD}{\mathcal D}
\newcommand{\cS}{\mathcal S}

\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Ss}{\mathbb S}
\DeclareMathOperator{\Var}{Var}

\allowdisplaybreaks[1]
\begin{document}
\hypersetup{allcolors=linkblue}
\begin{frontmatter}

\title{A Poincar\'e inequality on the based loop space\\ of a round sphere}

\author[nankai]{Haitian Liang\corref{corresponding}}
\ead{lianghaitian@mail.nankai.edu.cn}
\cortext[corresponding]{Corresponding author.}
\affiliation[nankai]{
  organization={Nankai University School of Mathematical Sciences},
  addressline={94~Weijin~Road, Nankai~District},
  city={Tianjin},
  postcode={300071},
  country={China}
}

\begin{abstract}
A Poincar\'e inequality on a path space bounds the variance of every
observable of a random path by the energy of its gradient along the
path, and is equivalent to a positive spectral gap of the associated
Ornstein--Uhlenbeck operator. Previous authors proved a weak
Poincar\'e inequality on loop spaces over compact simply connected
manifolds with positive Ricci curvature. We prove the classical
Poincar\'e inequality for the Brownian bridge of duration $T$ from
$o$ to $o$ on the round sphere $\mathbb S_R^n$. For each $n\ge 2$ and
$R,T>0$, the associated Ornstein--Uhlenbeck form has a positive
spectral gap uniform in the base point $o$. We use integration by
parts in both time directions to control the $L^2$ mass of centered
functions on loops with large dyadic increments. Together with a
second moment bound for the error in the endpoint derivative formula
for short bridges, this estimate reduces the argument to compactness
on a fixed partition. The spectral gap has been verified in Lean~4
for the model defined by the spherical heat kernel and the dyadic
limit of \mbox{parallel translations}.
\end{abstract}

\begin{keyword}
Brownian bridge \sep based loop space \sep Poincar\'e inequality \sep
Ornstein--Uhlenbeck operator \sep stochastic parallel translation
\MSC[2020] Primary 60H07, 60J65\quad Secondary 58J65, 60J46
\end{keyword}

\end{frontmatter}
\clearpage

\section{Introduction}\label{sec:intro}\label{source:1}

Let $M=\Ss_R^n\subset\R^{n+1}$ be the round sphere of radius $R>0$.
Write $p_t(x,y)$ for the heat kernel of $\frac12\Delta_M$ relative
to normalized area $\sigma$. For $o\in M$ and $T>0$ consider
\[
 L_{o,T}(M)=\{\omega\in C([0,T],M):\omega(0)=\omega(T)=o\},
 \qquad X_s(\omega)=\omega(s).
\]
We denote by $\mu=\mu_{o,o}^T$ the Brownian bridge on this space.
Let $U_s:\R^n\to T_{X_s}M$ be stochastic parallel translation of
a fixed isometry $u:\R^n\to T_oM$. Expectations without subscripts
refer to $\mu$.
For a smooth cylinder function $J=f(X_{s_1},\ldots,X_{s_m})$ and
$h\in H^1_0([0,T];\R^n)$~put
\begin{equation}\label{eq:diff}
 D_hJ=\sum_i\ip{\nabla_i f}{U_{s_i}h(s_i)}
     =\ip{D_0J}{\dot h}_{L^2(0,T)},\quad
 \cE(J)=\E\|D_0J\|_{L^2(0,T)}^2 .
\end{equation}
Here $h(0)=h(T)=0$ and the norm of $h$ is the $L^2$ norm of $\dot h$.
The representative $D_0J$ has integral zero. With
$\xi_i=U_{s_i}^*\nabla_i f$, it is given by
\begin{align}
 D_0J&=\sum_i(\ind_{(0,s_i]}-s_i/T)\xi_i,\label{eq:pin}\\
 \|D_0J\|_2^2&=\sum_{i,j}
  \left(s_i\wedge s_j-\frac{s_i s_j}{T}\right)\ip{\xi_i}{\xi_j}.
 \label{eq:kernel}
\end{align}
One may use smooth ambient extensions of $f$, since only the tangent
components enter these formulas. The times may be repeated and may
include $0,T$. We use the same notation for the closed form obtained
from the cylinder functions by closure of the gradient
\cite{Driver}, \cite[Section~1]{CLWweak}.

\begin{theorem}\label{thm:main}
Suppose $n\ge2$. For each $R,T>0$ there is a finite $C=C(n,R,T)>0$
such that, for every $o\in\Ss_R^n$ and every $J\in\cD(\cE)$,
\begin{equation}\label{eq:PI}
                 \Var_{\mu_{o,o}^T}J\le C\,\cE(J).
\end{equation}
The constant is independent of the initial orthonormal frame.
\end{theorem}

The distinction between irreducibility and a spectral gap is
important for pinned paths. Aida~\cite{AidaIrr} studied irreducibility
on loop spaces. Eberle~\cite{EberleNeg} gave examples of simply connected
compact manifolds with a closed geodesic having a neighbourhood of
constant negative curvature. For base points near that geodesic the
gap fails.
For hyperbolic space a Poincar\'e inequality was proved by Chen, Li
and Wu~\cite{CLWgap}. On simply connected compact manifolds with
strictly positive Ricci curvature, Chen, Li and Wu proved the weak
Poincar\'e inequality \cite[Theorem~5.1]{CLWweak}
\begin{equation}\label{eq:weak}
 \Var_\mu J\le s^{-\alpha}\cE(J)+s\|J\|_\infty^2,
 \qquad 0<s<s_0 ,
\end{equation}
for sufficiently small $\alpha>0$. Their unit-time statement applies
here. Indeed $Y_r=T^{-1/2}X_{Tr}$ is a unit-time bridge on
$\Ss_{R/\sqrt T}^n$, whose Ricci curvature is $(n-1)T/R^2$ times
the metric. Parallel frames correspond by identifying unit tangent
vectors in the ambient spaces. For the function
$f(\sqrt T\,Y_{s_1/T},\ldots,\sqrt T\,Y_{s_m/T})$ each derivative
acquires a factor $\sqrt T$ and the scalar kernel in
\eqref{eq:kernel} a factor $1/T$. Thus the energies agree.

For a centered sequence with $\E J^2=1$ and $\cE(J)\to0$, the
second term in \eqref{eq:weak} need not be small uniformly in the
sequence. The issue is whether the squared mass can concentrate on
exceptional loops. We use the midpoint decomposition of
Eberle~\cite{EberleLoc} and Chen, Li and Wu~\cite{CLWweak}. Our
first estimate controls this mass directly by changing the law of
the increments. Our second estimate makes it possible to sum the
cost of differentiating the conditional means over all fine levels.

Section~\ref{sec:gap} gives the reduction and proves
Theorem~\ref{thm:main} from these estimates. Section~\ref{sec:exit}
proves the estimate on exceptional loops. Sections~\ref{sec:grid}
and~\ref{grid:projection} treat differentiation of bridges and
conditional means. The appendices contain the analytic estimates,
the identification of the parallel frame, and a description of
the accompanying Lean proof~\cite{LiangCode}. Constants denoted by $C$ may change
from line to line and depend only on $n,R,T$ unless otherwise
specified.

\section{Reduction to a fixed partition}\label{sec:gap}\label{source:2}

\subsection{The estimates on a dyadic partition}\label{source:2.1}
Let $t_k=T2^{-k}$, $\G_k=\sigma(X_{jt_k}:0\le j\le 2^k)$ and
$P_k=\E[\,\cdot\mid\G_k]$. With $a_j=X_{jt_k}$ and $a_0=a_{2^k}=o$,
the law of the interior vertices is
\begin{equation}\label{eq:law}
 \frac{\prod_{j=0}^{2^k-1}p_{t_k}(a_j,a_{j+1})}{p_T(o,o)}
       \prod_{j=1}^{2^k-1}\sigma(\dd a_j).
\end{equation}
By the bridge property, conditional on the old vertices the pieces
between successive vertices are independent bridges.
A grid test of level $\ell$ is a smooth function of the vertices
of that level. Put $F=J-\E J$, $N=\E F^2$ and $f_k=P_k F$.
We use the smooth version of $f_k$ obtained by integrating the
remaining variables in \eqref{eq:law}. The denominators are strictly
positive on a compact product, so differentiation under these finite
integrals is valid. Set
\[
 q=2^{-1/4},\qquad d_*(x,y)=\tfrac{\pi}{2}|x-y|,\qquad
 M_k=\max_{0\le j<2^k}d_*(a_j,a_{j+1})^2 .
\]
Thus $d_*$ dominates geodesic distance. The sets of interest are
\begin{equation}\label{eq:good}
 \cS_k=\{M_k\le q^k\},\qquad G_k=\cS_k\cap\{M_{k+1}\le 9q^k\}.
\end{equation}

\begin{theorem}[Weighted exit estimate]\label{thm:exit}
For all sufficiently large $k$ and every grid test of level $\ell>k$,
\begin{equation}\label{eq:sharp}
              \E[\ind_{G_k^c}F^2]\le C q^{2k}(N+\cE(J)).
\end{equation}
\end{theorem}

The choice $t_k=T(q^k)^4$ balances two errors. The fourth-moment
bound on the increments will cost $t_k/(q^k)^2$, while the squared
error from the derivative of a midpoint mean will cost $O(q^{2k})$.
Both are summable.

Let $\lambda_{kj}$ be the piecewise linear tent of height one
supported on $[jt_k,(j+1)t_k]$ with peak at the midpoint.
For the standard basis $(e_\alpha)$ of $\R^n$ put
\[
 \mathcal T_k(J)=\frac{t_k}{4}\sum_{j,\alpha}
             \E|D_{\lambda_{kj}e_\alpha}J|^2.
\]
The derivatives of $\sqrt{t_k}\lambda_{kj}e_\alpha/2$ are
orthonormal over all levels, cells and coordinates. Indeed each
derivative is constant on each half of its cell and has integral
zero on that cell. By \eqref{eq:diff} and Bessel's inequality,
\begin{equation}\label{grid:bessel}
                \sum_{k\ge0}\mathcal T_k(J)\le\cE(J).
\end{equation}

\begin{proposition}[Gradients of conditional means]\label{grid:slopes}
Let $z_j=X_{(j+1/2)t_k}$. For all sufficiently large $k$ and all
grid tests,
\begin{equation}\label{grid:midpoint}
 \int_{G_k}t_k\sum_j|\nabla_{z_j} f_{k+1}|^2\,\dd\mu
       \le 8\mathcal T_k(J)+C q^k N.
\end{equation}
For each fixed $k$ with $t_k\le1$ there is a finite $K_k$ such that
\begin{equation}\label{grid:fixed}
 \E\sum_{j=1}^{2^k-1}|\nabla_{a_j} f_k|^2
 \le K_k(N+\cE(J)).
\end{equation}
All constants are independent of the observation level of $J$.
\end{proposition}

We use one local fact about the conditional distribution of the new
vertices. Its proof is given in \ref{sec:lens}.
\begin{lemma}\label{lem:lens}
Given the old vertices in $\cS_k$, let $\nu$ be the law of the
midpoints, $p=\nu(G_k)$ and $\bar\nu=\nu(\,\cdot\mid G_k)$.
For all sufficiently large $k$, $1-p\le C q^k$ and
\begin{equation}\label{lens:pi}
 \Var_{\bar\nu} g\le C t_k\int\sum_j|\nabla_{z_j}g|^2\,\dd\bar\nu
\end{equation}
for every smooth function of the midpoints.
\end{lemma}

\subsection{Summation of the increments}\label{source:2.2}
Write $g=f_{k+1}$. For fixed old vertices, use the representation
of the variance as half the integral of $(g(z)-g(z'))^2$ over
two independent copies. The part with both copies in $G_k$ equals
$p^2\Var_{\bar\nu}g$. On the rest use
$(g(z)-g(z'))^2\le2g(z)^2+2g(z')^2$. Consequently
\[
 \Var_\nu g\le p^2\Var_{\bar\nu}g+
   2\int_{G_k^c}g^2\,\dd\nu+2(1-p)\int g^2\,\dd\nu .
\]
If the old vertices are outside $\cS_k$, the second term alone
suffices. Otherwise apply Lemma~\ref{lem:lens} to the first and
third terms. Integrating over the old vertices, using $p^2\le p$
and conditional Jensen on $G_k^c\in\G_{k+1}$, gives
\begin{align*}
 \|f_{k+1}-f_k\|_2^2
 &\le C\int_{G_k}t_k\sum_j|\nabla_{z_j} f_{k+1}|^2\,\dd\mu
      +2\E[\ind_{G_k^c}F^2]+C q^kN.
\end{align*}
For $\ell>k$ apply \eqref{eq:sharp} and \eqref{grid:midpoint}.
For $\ell\le k$ the increment is zero. Hence, uniformly over all
grid tests, for $k$ large enough,
\begin{equation}\label{gap:step}
 \|f_{k+1}-f_k\|_2^2
 \le C_1\mathcal T_k(J)+C_2 q^k(N+\cE(J)).
\end{equation}
Orthogonality, $f_k=F$ for $k\ge\ell$ and \eqref{grid:bessel} imply for every
sufficiently large $b$,
\begin{equation}\label{gap:sum}
 N\le\|P_b F\|_2^2+C_1\cE(J)+\frac{C_2 q^b}{1-q}(N+\cE(J)).
\end{equation}

\subsection{The role of the weak Poincar\'e inequality}\label{source:2.3}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $o,u$. The kernel of the closed gradient consists of constants.
Indeed, if $J_i\to H$ in $L^2$ and $\cE(J_i)\to0$ for cylinder
functions, apply \eqref{eq:weak} to $\arctan J_i$. The energy is
at most $\cE(J_i)$ by the chain rule. First let $i\to\infty$ with
$s$ fixed and then let $s\downarrow0$. This yields
$\Var_\mu(\arctan H)=0$, as required.

Choose $b$ once and for all so that $t_b\le1$ and the last
coefficient in \eqref{gap:sum} is less than $1/2$. If the inequality
fails on grid tests, there are centered grid tests $F_i$ with
$\|F_i\|_2=1$ and $\cE(F_i)\to0$. Pass to a subsequence converging
weakly in $L^2$ to $H$. The closed gradient has a weakly closed
graph, being a closed linear subspace. Hence $H$ has zero gradient
and zero mean, so $H=0$.

By \eqref{grid:fixed}, $P_b F_i$ is bounded in $H^1$ on the fixed
compact manifold $M^{2^b-1}$. Indeed the density in \eqref{eq:law}
is bounded above and away from zero for this $b$. The Rellich
compactness theorem gives a strongly convergent subsequence in
$L^2$. Its limit must be zero since $P_b$ is a bounded projection.
Equation~\eqref{gap:sum} now gives $1\le1/2$, a contradiction.

For arbitrary observation times replace each $s_i$ by
$t_\ell\lfloor s_i/t_\ell\rfloor$. The values converge in $L^2$ by
continuity and compactness. Formula~\eqref{eq:pin} gives convergence
of the gradients in $L^2$ as the frames are continuous and the
indicators converge in $L^2(0,T)$. This proves \eqref{eq:PI} on
cylinders and hence on the closed domain. Finally a rotation taking
$o$ to another base point carries the bridge and parallel frame
to their counterparts there. A change of initial frame multiplies
all $\xi_i$ by the same orthogonal matrix. Formula~\eqref{eq:kernel}
therefore gives one constant for all base points and frames.
\end{proof}

\section{The weighted exit estimate}\label{sec:exit}\label{source:3}

\subsection{The law tilted by a test function}\label{source:3.1}
Fix a grid test $J$ of level $\ell$ and assume $N>0$. Define
\begin{equation}\label{exit:tilt}
 \dd Q=\frac{F^2+N}{2N}\,\dd\mu,\qquad H=1+\frac{\cE(J)}{N}.
\end{equation}
Then $\E[\ind_A F^2]\le2NQ(A)$. The density of $Q$ is bounded
by a finite constant $D_F$, possibly large. We will use $D_F$ only
to choose the auxiliary mesh after fixing $J$.

Let $m\ge\max(2,\ell)$, $M'=2^m=4p$, $\delta=t_m$ and
$L=p\delta=T/4$. In this section write $x_j=X_{j\delta}$,
$\Delta_j=x_{j+1}-x_j$, $\F_j=\sigma(x_0,\ldots,x_j)$ and
$\mathsf P_j=\E_Q[\,\cdot\mid\F_j]$. Denote by $\Pi_{xy}$ the
reflection in the hyperplane perpendicular to $x+y$, with
$\Pi_{x,-x}=I$. On tangent vectors this is short-arc parallel
translation for $y\ne-x$,
\begin{equation}\label{bridge:edge}
 \Pi_{xy}w=w-\frac{\ip{w}{y}}{R^2+\ip{x}{y}}(x+y),\qquad w\perp x.
\end{equation}
Indeed it takes the initial tangent of the oriented arc to its
terminal tangent and fixes vectors normal to the plane of the arc.
Set $U_0=u$, $U_{j+1}=\Pi_{x_jx_{j+1}}U_j$ on this mesh. We denote
the corresponding step process by $U^{[m]}$, using the left vertex
on each interval. It converges uniformly almost surely to the
stochastic frame by \ref{sec:bridge}. Put
\[
 Z_j=U_j^*\Delta_j=U_j^*x_{j+1},\qquad a_j=\mathsf P_j Z_j.
\]
We will show that the conditional means $a_j$ have total squared
norm $O(\delta H)$ on the first half of the grid, in either time
direction. The terminal condition is the reason for working with
half of the time interval.

We need the following two estimates for all sufficiently large $m$,
with $B_4,B_2$ independent of $J$,
\begin{equation}\label{exit:budget}
 \sum_{j<M'}\E_Q|\Delta_j|^4\le B_4\delta,\qquad
 \sum_{j<M'}\|Z_j\|_{2,Q}^2\le B_2 .
\end{equation}
Under free Brownian motion the chord lengths of successive steps
are independent and identically distributed by rotational invariance
and the Markov property. By \eqref{heat:mom} their fourth and eighth
moments are at most $C\delta^2$ and $C\delta^4$. The sum of fourth
powers over the first half therefore has free mean at most $C\delta$
and free variance at most $C\delta^3$. On that half the bridge has
density $p_{T/2}(x_{2p},o)/p_T(o,o)\le C$ relative to free motion.
The $Q$-expectation of the absolute deviation from the free mean is
thus at most $C\sqrt{D_F\delta^3}\le\delta$ eventually. Apply the
same argument from the other end and use
$\delta|Z_j|^2\le|\Delta_j|^4+\delta^2$ to obtain \eqref{exit:budget}.

\subsection{Predictable variations}\label{source:3.2}
Take $h_0=h_{M'}=0$ with $h_{j+1}\in L^2(\F_j,Q;\R^n)$.
For the piecewise linear interpolation of these values define
\[
 c=\frac{n-1}{2R^2},\qquad d_j=\frac{h_{j+1}-h_j}{\delta},\qquad
 z_j=d_j+c h_{j+1},\qquad \|z\|_*^2=\E_Q P_h ,
\]
where, by expansion of the square and telescoping,
\begin{equation}\label{exit:path}
 P_h=\delta\sum_{j<M'}|z_j|^2
   =(1+c\delta)\delta\sum_{j<M'}|d_j|^2
       +c^2\delta\sum_{j<M'}|h_{j+1}|^2 .
\end{equation}
Let $\cE_m(J)$ denote the energy using $U^{[m]}$ in \eqref{eq:pin}.

\begin{lemma}\label{exit:duallemma}
For all sufficiently fine meshes, simultaneously for all these variations,
\begin{equation}\label{exit:dual}
 \left|\E_Q\sum_{j<M'}\ip{Z_j}{z_j}\right|
 \le D\|z\|_*,\qquad D=1+\sqrt{2\cE_m(J)/N}.
\end{equation}
\end{lemma}
\begin{proof}
First take bounded predictable $h$. Write $V_j=U_j h_j$,
$v_j=v(x_j,x_{j+1})$ where $v(x,y)=(1+\ip{x}{y}/R^2)/2$.
Fix a smooth $\phi:\R\to[0,1]$ equal to zero on $(-\infty,1/2]$
and one on $[3/4,\infty)$. Let $\chi=\prod_{j<M'}\phi(v_j)$
and write $L_\delta(v)=\delta\,\partial_v\log\mathsf p_\delta(v)/(2R^2)$
for the scaled logarithmic derivative of the radial profile.

Integrating by parts at each interior vertex in \eqref{eq:law} gives
\begin{align}
 \E[\chi\,\dd f(V)]&=\E[f S_m(h)],\label{exit:score}\\
 S_m(h)&=\chi\sum_{j<M'}\ip{Z_j}{B_j(v_j)}-\dd\chi(V),\qquad
 B_j(v)=\frac{c h_{j+1}}{v}+L_\delta(v)d_j .\notag
\end{align}
Here we set $B_j=0$ on $v<1/2$. Indeed, when integrating in
$y=x_{j+1}$, $w=U_jh_{j+1}$ is fixed. Taking the tangent trace
in \eqref{bridge:edge} gives
\[
 -\operatorname{div}_y(\Pi_{x_j y}w)
     =(n-1)\ip{w}{y}/(R^2+\ip{x_j}{y}).
\]
The derivative of $x_j+y$ contributes $n$ to this coefficient
and that of the scalar quotient contributes $-1$.
Also $\dd v_j(V)=-\delta\ip{d_j}{Z_j}/(2R^2)$ since
$\Pi_{x_j y}x_j=-y$. This accounts for the derivative of the density
and the cutoff. The cutoff removes the antipodal singularity.
Predictability ensures that the calculation uses no derivatives of $h$.

We give the uniform error bound since the variations will depend on
the mesh. Put $s_j=|d_j|+c|h_{j+1}|$, $r_j=|\Delta_j|$ and
$A_m=\{\max_j r_j>R\}$. By \eqref{heat:near} and the support of $\phi$,
\[
 \left|S_m(h)-\sum_{j<M'}\ip{Z_j}{z_j}\right|
 \le C\sum_{j<M'} s_j r_j(\delta+r_j^2+\ind_{A_m}).
\]
Indeed $|1/v_j-1|\le2(1-v_j)$ on the support, $\chi=1$ off
$A_m$, and $|\dd\chi(V)|\le C\delta\sum_j s_jr_j$.
By the half-interval comparison and \eqref{heat:mom},
$\E_Q r_j^{2a}\le C_a D_F\delta^a$ for $a=1,3,4$, so
$Q(A_m)\le C D_F\delta^3$. Since
$\delta\sum_j s_j^2\le2P_h$, Cauchy--Schwarz in the sum and
then under $Q$ bounds the expected absolute error by
\[
 C\|z\|_*\left(\delta^{-1}\sum_{j<M'}
  \E_Q[r_j^2(\delta+r_j^2+\ind_{A_m})^2]\right)^{1/2}
 \le C\sqrt{D_F\delta}\,\|z\|_* .
\]
This coefficient is at most one for every sufficiently large $m$.

Apply \eqref{exit:score} to $f=F^2+N$. By \eqref{exit:path},
$|\dd F(V)|\le\|D_0^{U^{[m]}}J\|_2\sqrt{P_h}$ pointwise, where
the superscript indicates the frame in \eqref{eq:pin}. Hence
\[
 |\E_Q S_m(h)|=N^{-1}|\E[\chi F\,\dd F(V)]|
 \le\sqrt{2\cE_m(J)/N}\,\|z\|_* .
\]
This proves \eqref{exit:dual}. On each fixed mesh choose Borel
versions depending only on the preceding vertices and truncate each
entry. Both sides are continuous under $L^2(Q)$ convergence of this
finite collection, giving the assertion for the stated class.
\end{proof}

\subsection{The contraction between the two middle quarters}\label{source:3.3}

Let
\[
 I_1=\{p,\ldots,2p-1\},\qquad I_2=\{2p,\ldots,3p-1\},\qquad
 Y_i=\sum_{j\in I_i}Z_j .
\]
Use \eqref{exit:dual} for directions pinned already at $3p$ and
extended by zero thereafter. The differences $Z_j-a_j$ are pairwise orthogonal in $L^2(Q)$.
Indeed the earlier difference is measurable at the later left endpoint,
where the later difference has conditional mean zero. By orthogonal
projection and \eqref{exit:budget},
\begin{equation}\label{exit:noise}
 \left\|Y_1-\sum_{j\in I_1}a_j\right\|_{2,Q}^2
 =\sum_{j\in I_1}\big(\|Z_j\|_{2,Q}^2-\|a_j\|_{2,Q}^2\big)\le B_2 .
\end{equation}

Given $u_j\in L^2(\F_j,Q;\R^n)$ for $j<2p$, put
$\omega=1+c\delta$ and set
\begin{equation}\label{exit:splice}
 \eta=\frac{\sum_{j<2p}\omega^j u_j}{\sum_{j\in I_2}\omega^j},
 \qquad
 z_j=\begin{cases}
 u_j & 0\le j<2p,\\
 -\eta & j\in I_2,\\
 0 & 3p\le j<M' .
 \end{cases}
\end{equation}
The vector $\eta$ is known by time $2p\delta$ and
$\sum_{j<3p}\omega^j z_j=0$. Solving
$\omega h_{j+1}=h_j+\delta z_j$ from $h_0=0$ gives
\[
 h_j=\delta\omega^{-j}\sum_{i<j}\omega^i z_i.
\]
Thus $h_{j+1}$ is $\F_j$-measurable and $h_{3p}=0$. This verifies
the pinning and predictability required for \eqref{exit:dual}.

Write $A=\sum_{j<2p}\|u_j\|_{2,Q}^2$. The denominator in
\eqref{exit:splice} is at least $p\omega^{2p}$, while the norm of
the numerator is at most $\omega^{2p}\sqrt{2pA}$. Hence
$p\|\eta\|_{2,Q}^2\le2A$ and $\|z\|_*^2\le 4\delta A$.
For $j<2p$ the expectation against $u_j$ is unchanged if $Z_j$ is
replaced by $a_j$. Applying \eqref{exit:dual} yields
\begin{equation}\label{exit:quarters}
 \left|\sum_{j<2p}\E_Q\ip{a_j}{u_j}-\E_Q\ip{Y_2}{\eta}\right|
 \le 2D\sqrt{\delta A}.
\end{equation}

\emph{First test.}
Set $\xi=\sum_{j\in I_1}a_j$ and take
$u_j=\ind_{I_1}(j)\mathsf P_j\xi$. The first term in
\eqref{exit:quarters} is $\|\xi\|_{2,Q}^2$ by self-adjointness of
$\mathsf P_j$, and $A\le p\|\xi\|_{2,Q}^2$. The weights over $I_2$
are exactly $\omega^p$ times those over $I_1$. It follows that
\[
 \|\eta\|_{2,Q}\le\omega^{-p}\|\xi\|_{2,Q}
 \le\rho\|\xi\|_{2,Q},\qquad
 \rho=(1+cL)^{-1}<1 ,
\]
since $(1+c\delta)^p\ge1+cp\delta=1+cL$.
If $\|\xi\|_{2,Q}>0$, divide \eqref{exit:quarters} after applying
Cauchy--Schwarz by this norm. We get
$\|\xi\|_{2,Q}\le\rho\|Y_2\|_{2,Q}+2D\sqrt L$, which also holds at
zero. By \eqref{exit:noise},
\begin{equation}\label{exit:forward}
 \|Y_1\|_{2,Q}\le \rho\|Y_2\|_{2,Q}+\sqrt{B_2}+2D\sqrt L .
\end{equation}
The loss $1-\rho$ is strictly positive precisely because $n-1>0$.
With $c=0$, the two inequalities obtained by reversing time would give
no bound on the sum of the two norms.

\emph{Reversal.}
Write $\mathcal R X(s)=X_{T-s}$ and $\widehat J=J\circ\mathcal R$.
The factorization \eqref{eq:law} and symmetry of $p_t$ give
$\mathcal R_*\mu=\mu$. Thus the variance $N$ is unchanged and the
tilted law for $\widehat J$ is $\widehat Q=\mathcal R_* Q$.
The reversed test is again aligned with every grid of level $m\ge\ell$.

For a fixed array let $O$ be the orthogonal map of $\R^n$ such that
$U_{M'}=uO$. It exists because $U_{M'}$ and $u$ are isometries onto
$o^\perp$. Use the same initial frame $u$ on the reversed array.
Since each $\Pi_{xy}=\Pi_{yx}$ is an involution, cancellation gives
$\widehat U_{M'-j}=U_j O^{-1}$. In particular
\[
 \widehat Z_{M'-1-j}
 = O U_{j+1}^*x_j
 = O U_j^*\Pi_{x_jx_{j+1}}x_j
 =-O Z_j .
\]
The same $O$ acts on every increment of this array. Thus the two
middle sums are interchanged up to $-O$, and
$\|\widehat Y_1\|_{2,\widehat Q}=\|Y_2\|_{2,Q}$,
$\|\widehat Y_2\|_{2,\widehat Q}=\|Y_1\|_{2,Q}$. No assertion about
reversing a conditional expectation is needed.

At the observation times each coordinate of the polygonal gradient
in \eqref{eq:pin} is transformed by $O$. Also
\[
 (T-s)\wedge(T-t)-(T-s)(T-t)/T=s\wedge t-st/T .
\]
Formula \eqref{eq:kernel} therefore gives
$\cE_m(\widehat J)=\cE_m(J)$ exactly. We can choose $m$ large enough
for \eqref{exit:budget} and \eqref{exit:dual} for both tests with
the same $B_4$ and $D$. Adding \eqref{exit:forward} and its reversed
version gives
\begin{equation}\label{exit:pair}
 \|Y_1\|_{2,Q}+\|Y_2\|_{2,Q}
 \le\frac{2(\sqrt{B_2}+2D\sqrt L)}{1-\rho}.
\end{equation}

\emph{Second test.}
Now take $u_j=a_j$ for $j<2p$. We have
$A\le\|Y_2\|_{2,Q}\sqrt{2A/p}+2D\sqrt{\delta A}$ by
\eqref{exit:quarters}. Dividing by $\sqrt A$ when $A>0$ and squaring
gives, also for $A=0$,
\[
 \frac1\delta\sum_{j<2p}\|a_j\|_{2,Q}^2
 \le 8D^2+\frac4L\|Y_2\|_{2,Q}^2
 \le K(D^2+B_2),\qquad K=8+\frac{32(1+4L)}{(1-\rho)^2 L}.
\]
In the last step use \eqref{exit:pair} and
$(\sqrt{B_2}+2D\sqrt L)^2\le 2(1+4L)(B_2+D^2)$.
The same estimate applies to the first half of the reversed array.

For fixed $J$, \eqref{bridge:uniform}, \eqref{eq:kernel} and
boundedness of the derivatives on the compact product imply
$\cE_m(J)\to\cE(J)$ by dominated convergence. Taking $m$ sufficiently
large that $\cE_m(J)\le\cE(J)+N$ gives $D^2\le 6H$.
With $C_a=K(6+B_2)$ we conclude
\begin{equation}\label{exit:drift}
 \sum_{j<2p}\|a_j\|_{2,Q}^2\le C_a\delta H,\qquad
 \sum_{j<2p}\|\widehat a_j\|_{2,\widehat Q}^2\le C_a\delta H .
\end{equation}
Here $\widehat a_j$ is the conditional mean taken under $\widehat Q$
in its own forward filtration. Both bounds use the original $H$.

\subsection{From tangent coordinates to chord increments}\label{source:3.4}

Set $d'_j=\mathsf P_j\Delta_j$, $W_j=\Delta_j-d'_j$ and
$b_j=\mathsf P_j|\Delta_j|^2$. Since
$\ip{x_j}{\Delta_j}=-|\Delta_j|^2/2$ and $U_j$ maps onto
$x_j^\perp$, we have
\[
 \Delta_j=U_jZ_j-\frac{x_j}{2R^2}|\Delta_j|^2,\qquad
 d'_j=U_j a_j-\frac{x_j}{2R^2}b_j .
\]
The second equality uses measurability of $U_j,x_j$ at the left
endpoint. In particular
\begin{equation}\label{exit:radial}
 \|d'_j\|_{2,Q}^2
 \le 2\|a_j\|_{2,Q}^2+\frac1{2R^2}\E_Q|\Delta_j|^4 ,
\end{equation}
since $\E_Q b_j^2\le\E_Q|\Delta_j|^4$.
Combining \eqref{exit:budget}, \eqref{exit:drift} and
\eqref{exit:radial} gives
\begin{equation}\label{exit:chorddrift}
 \sum_{j<2p}\|d'_j\|_{2,Q}^2
 \le \big(2C_a+B_4/(2R^2)\big)\delta H .
\end{equation}
The same conclusion holds for the reversed law.

\subsection{Proof of the weighted exit estimate}\label{source:3.5}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:exit}]
For $I$ a block of $s$ consecutive fine steps, put $V_I=\sum_{j\in I}W_j$
and $D_I=\sum_{j\in I}d'_j$. The fourth moment inequality for
martingale differences and Cauchy--Schwarz give
\begin{align*}
 \E_Q|V_I|^4&\le C\E_Q\left(\sum_{j\in I}|W_j|^2\right)^2
            \le Cs\sum_{j\in I}\E_Q|\Delta_j|^4,\\
 \E_Q|D_I|^2&\le s\sum_{j\in I}\E_Q|d'_j|^2 .
\end{align*}
For the first inequality one can also expand the fourth power after
each step. If $A$ is the largest fourth moment of a partial sum in
$I$, the linear terms have mean zero and the remaining terms give
$A\le8\sqrt A\sum_j(\E_Q|W_j|^4)^{1/2}+3\sum_j\E_Q|W_j|^4$.
This yields the same bound since $\E_Q|W_j|^4\le16\E_Q|\Delta_j|^4$.

Fix $1\le k\le\ell$. Partition the first half into the level $k$
edges, each containing $s=2^{m-k}$ steps. By \eqref{exit:budget}
and \eqref{exit:chorddrift},
\[
 \sum_I\E_Q|V_I|^4\le Ct_k,\qquad
 \sum_I\E_Q|D_I|^2\le Ct_k H .
\]
On a violation of the old constraint by $I$, the chord $V_I+D_I$
satisfies $(\pi/2)^2|V_I+D_I|^2>q^k$. Thus one of its two summands
has norm greater than $q^{k/2}/\pi$. Markov's inequality on the
first half and the same calculation in reversed time on the second
give
\[
 Q(\cS_k^c)\le C t_k(q^{-2k}+H q^{-k})\le C H q^{2k}.
\]
For $\ell>k$, apply this at both $k$ and $k+1$ and use
$G_k^c\subset\cS_k^c\cup\cS_{k+1}^c$. Multiplication by $2N$
in \eqref{exit:tilt} proves \eqref{eq:sharp}. The auxiliary level
has disappeared, so the constants are uniform in the test.
\end{proof}

\section{The initial point derivative on a finite bridge}\label{sec:grid}\label{source:4}

We now allow distinct endpoints. A direct derivative of the
density produces a logarithmic derivative at the first mesh interval,
whose second moment can grow as the mesh is refined. We move the
derivative successively through the interior vertices. The resulting
error is a sum of martingale differences. The cancellation in
\eqref{grid:cancel} is essential for the dependence on the distance
between the two endpoints.

\subsection{Successive transfers of a derivative}\label{source:4.1}
Let $x_0=X$, $x_b=y$ be points on $\Ss_R^n$, and let $s_0,\ldots,s_{b-1}$
be positive with sum $\tau$, where $b\ge2$. Write $\nu$ for the law
\begin{equation}\label{grid:density}
 \dd\nu(x_1,\ldots,x_{b-1})=
 \frac{\prod_{j=0}^{b-1}p_{s_j}(x_j,x_{j+1})}{p_\tau(X,y)}
                 \prod_{j=1}^{b-1}\dd\sigma(x_j).
\end{equation}
Successive applications of the semigroup identity show that $\nu$ is
a probability. Given the past up to $x_j=x$, write $z=x_{j+1}$,
$s=s_j$, $t=\sum_{i>j}s_i$. For $0\le j\le b-2$, the conditional
density of $z$ with respect to $\sigma$ is
\[
 \rho_{s,t}(x,z;y)=\frac{p_s(x,z)p_t(z,y)}{p_{s+t}(x,y)}.
\]
For $w\perp x$ let $A_{s,t}(x,z;y,w)=\partial_{x,w}\log\rho_{s,t}(x,z;y)$.
Differentiating the first factor and the denominator in
\eqref{grid:density} shows that the derivative of $\int f\,\dd\nu$
in the initial point is the integral of $f A_{s_0,\tau-s_0}(X,x_1;y,w)$
for bounded Borel $f$ depending only on the interior variables. Indeed all the
derivatives are bounded on a compact neighbourhood of the configurations
at fixed positive times, and the denominator is bounded away from zero
there. In particular $A_{s,t}$ has conditional mean zero.

Let $D=R^2+\ip{x}{z}$ and let $\psi(D)=\phi(D/(2R^2))$, with the smooth
transition $\phi$ from zero to one on $[1/2,3/4]$, constant on either
side, $0\le\phi\le1$. Define
\begin{align*}
 W(x,z;w)&=\psi(D)\left(w-\frac{\ip{w}{z}}{D}(x+z)\right),&
 V_{s,t}(x,z;w)&=\frac{t}{s+t}W(x,z;w).
\end{align*}
The first expression is extended by zero on the neighbourhood of
antipodal pairs where $\psi=0$. It is tangent at $z$, and $|W|\le|w|$
by the reflection formula \eqref{bridge:edge} for $w\perp x$.
The one-step error is
\begin{equation}\label{grid:error}
 S_{s,t}(x,z;y,w)=-\operatorname{div}_z V_{s,t}
   -\ip{\nabla_z\log\rho_{s,t}}{V_{s,t}}-A_{s,t}.
\end{equation}
Using $\psi(D)/D=0$ at $D=0$, we have, with $\alpha=\ip{w}{z}$,
\[
 -\operatorname{div}_z W=
       \left(\frac{(n-1)\psi(D)}D+\psi'(D)\right)\alpha .
\]
To see the coefficient, take the trace of the differential of the
uncut field on $T_z\Ss_R^n$. The derivative of the vector $x+z$
contributes $-n\alpha/D$ and that of $\alpha/D$ contributes $\alpha/D$.
The derivative of the cutoff gives $-\psi'(D)\alpha$ since the uncut
vector has inner product $-\alpha$ with $x$. Integration by parts
against $\rho_{s,t}\,\dd\sigma$ gives
\[
 \int \dd f_z[V_{s,t}]\rho_{s,t}\,\dd\sigma
    =\int f(A_{s,t}+S_{s,t})\rho_{s,t}\,\dd\sigma .
\]
Taking $f=1$ shows that $S_{s,t}$ has conditional mean zero.

Starting with $w_0=\xi\perp X$, define
\[
 w_{j+1}=V_{s,t}(x_j,x_{j+1};w_j),\quad
 S_j=S_{s,t}(x_j,x_{j+1};y,w_j),\quad S_\pi=\sum_{j=0}^{b-2}S_j .
\]
Then for each ambient $C^1$ function $f$ of the interior array,
\begin{align}
 \partial_{X,\xi}\int f\,\dd\nu
 &=\int \dd f[(w_1,\ldots,w_{b-1})]\,\dd\nu
                -\int f S_\pi\,\dd\nu,\label{grid:derivative}\\
 \int S_\pi\,\dd\nu&=0,\qquad
 \int S_\pi^2\,\dd\nu=\sum_{j=0}^{b-2}\int S_j^2\,\dd\nu .
 \label{grid:orth}
\end{align}
Indeed, condition on all variables except $z=x_{j+1}$. If another
interior vertex $x_{j+2}$ follows, the part of the joint density
depending on $z$ is proportional to
$p_s(x,z)p_{s_{j+1}}(z,x_{j+2})$. Its logarithmic derivative along
$V_{s,t}$ differs from that of $\rho_{s,t}$ by the next initial score
$A_{s_{j+1},t-s_{j+1}}(z,x_{j+2};y,w_{j+1})$. Thus the integral of
the $z$-derivative of $f$ in direction $w_{j+1}$ equals the integral
of $f$ times the current score plus $S_j$ minus the next score.
At the last interior vertex there is no next score. The scores telescope
to the first one. The vector $w_j$ depends only on
$x_0,\ldots,x_j$, so this argument never differentiates it. The same fact and
the conditional centering give \eqref{grid:orth}.

\Needspace{14\baselineskip}
\subsection{A uniform bound for the sum of errors}\label{source:4.2}

\begin{proposition}\label{grid:mesh}
Let $s_j=s=\tau/(m+2)$, $b=m+2$, and $|\xi|\le1$.
For each $0<\tau\le1$ there is $M_\tau<\infty$ such that, for all
sufficiently large $m$, $\int S_\pi^2\,\dd\nu\le M_\tau$ for all
$X,y,\xi$. Moreover there exist $C,\delta>0$ depending only on $n,R$
such that for each $0<\tau\le\delta$, all sufficiently large $m$,
and all $X,y,\xi$ with $|X-y|^2\le\delta$,
\begin{equation}\label{grid:moment}
 \int S_\pi^2\,\dd\nu\le C\left(\tau+\frac{|X-y|^4}{\tau}\right).
\end{equation}
The lower bound on $m$ may depend on $\tau$. The same $S_\pi$ works
in \eqref{grid:derivative} for every $f$.
\end{proposition}

\begin{proof}
We give the details of the cancellation, the estimates on pairs of
successive vertices and the summation over the mesh.

\smallskip
\noindent\emph{A predictable correction.}
Put $L_u(x,z)=L_u(v(x,z))$ with $L_u(v)=u b'_u(v)/(2R^2)$ as in
\eqref{heat:scaled}. Thus
$u\partial_{x,w}\log p_u(x,z)=L_u(x,z)\ip{w}{z}$.
For a single step set
\[
 H_{s,t}(x,z;y,w)=(s+t)S_{s,t}(x,z;y,w)
           -[L_{s+t}(x,y)-L_t(x,y)]\ip{w}{y}.
\]
The subtracted term is known before the step. Its cross term with
$S_{s,t}$ has conditional integral zero, so the conditional mean
square of $H_{s,t}$ dominates that of $(s+t)S_{s,t}$.
The product of the successive time ratios through the first $j$
steps is $(s+t)/\tau$ at the start of step $j$. Consequently
$\bar w_j=\tau w_j/(s+t)$ has norm at most one. Linearity in $w$
and \eqref{grid:orth} give
\begin{equation}\label{grid:shifted}
 \int S_\pi^2\,\dd\nu\le
 \frac1{\tau^2}\sum_{j=0}^{b-2}
   \int H_{s,t}(x_j,x_{j+1};y,\bar w_j)^2\,\dd\nu .
\end{equation}

\smallskip
\noindent\emph{A bound independent of the incoming vector.}
Write $H=H_{s,t}(x,z;y,w)$, $r=|z-x|$, $d=|y-x|$,
$\alpha=\ip{w}{z}$ and $\beta=\ip{w}{y}$. Assume $|w|\le1$,
$0<s\le t\le1$. For $r\le R/3$ the cutoff is one and
\eqref{grid:error} gives the exact identity
\begin{equation}\label{grid:cancel}
 H=\frac{t(n-1)\alpha}{D}-L_s(x,z)\alpha
      +L_t(z,y)\frac{\ip{x+z}{y}}{D}\alpha
      +[L_t(x,y)-L_t(z,y)]\beta .
\end{equation}
In deriving it one uses $\ip{W}{x}=-\alpha$ and
$\ip{W}{y}=\beta-\ip{x+z}{y}\alpha/D$. If also $d\le R/3$, all
three scalar arguments are at least $1/2$. We have $|\alpha|\le r$,
$|\beta|\le d$ and
\[
 \left|\frac{\ip{x+z}{y}}{D}-1\right|\le C(d^2+r^2),\qquad
 |v(x,y)-v(z,y)|\le C(rd+r^2).
\]
Indeed $\ip{x+z}{y-x}=-d^2+\ip{z-x}{y-x}$ and
$\ip{x-z}{x}=r^2/2$. In the two terms proportional to $L_s(x,z)$
and $L_t(z,y)$ the contributions of the constant one cancel. Using
the bounds in \eqref{heat:near} and $rd\le(r^2+d^2)/2$ gives
$|H|\le Cr(s+t+d^2+r^2)$. For $d>R/3$ and $r\le R/3$,
the global bounds $|L_t|\le C/t$ and
$\operatorname{Lip}(L_t)\le C/t^3$ instead give $|H|\le Cr/t^3$.
Here $L_s(x,z)$ stays bounded since $r$ is small.

The global estimate $\sqrt v\,|L_u(v)|\le C$ in
\eqref{heat:global} controls the region containing the cutoff since
$|\ip{w}{y}|\le |x+y|=2R\sqrt{v(x,y)}$ for unit $w\perp x$.
Since $W$ is tangent at $z$ and its divergence is bounded, the identity
\begin{align*}
 sH={}&-st\operatorname{div}_z W
   -tL_s(z,x)\ip{W}{x}-sL_t(z,y)\ip{W}{y}\\
 &\quad -(s+t)L_s(x,z)\ip{w}{z}+sL_t(x,y)\ip{w}{y}
\end{align*}
therefore gives $|H|\le C/s$ on the whole sphere.

For either $e=x$ or $e=z$ put
\[
 J_{s,t}(e)=(s+t)^2+|y-e|^4+t^{-6}\ind_{\{|y-e|>R/6\}} .
\]
If $r\le R/6$ and $|y-e|\le R/6$, then $d\le|y-e|+r\le R/3$.
Combining the three estimates just proved yields, for both choices of $e$,
\begin{equation}\label{grid:envelope}
 H^2\le C\left(r^2 J_{s,t}(e)+r^6+
                s^{-2}\ind_{\{r>R/6\}}\right).
\end{equation}
All the dependence on the carried vector has disappeared from this
measurable majorant. This is needed when we integrate in reverse order.

By Lemma~\ref{lem:pair} below, at every step the expectation of
the majorant in \eqref{grid:envelope}, with $e$ chosen as there,
is at most $Cs(\tau^2+|X-y|^4+s)$ in the short, near-diagonal case
and $C_\tau s$ for fixed duration and arbitrary endpoints.
There are $b-1$ steps in \eqref{grid:shifted} and $bs=\tau$.
For each $\tau$ take the mesh fine enough that $s\le\tau^2$.
Dividing the sum by $\tau^2$ proves \eqref{grid:moment} and the
fixed-time bound.
\end{proof}

\section{Gradients of the conditional means}\label{grid:projection}\label{source:5}
We prove Proposition~\ref{grid:slopes}. In estimating
\eqref{grid:midpoint}, the number of conditional bridges increases
with $k$. The centering in \eqref{grid:orth} allows us to estimate
all their contributions at once.

\subsection{Differentiation on the product of the bridges}\label{source:5.1}
Write $t=t_k$, $a_j=X_{jt}$, $z_j=X_{(j+1/2)t}$ for the old vertices
and midpoints, with $a_0=a_{2^k}=o$. Given $\G_{k+1}$ orient the two
halves in each cell from $z_j$ towards $y_{j0}=a_j$ and $y_{j1}=a_{j+1}$.
Divide each half of duration $\tau=t/2$ into $b=2^{l+1}$ steps of length
$s=\tau/b$. Write $u_{ji,h}$ for the successive vertices in this order,
including $u_{ji,0}=z_j$ and $u_{ji,b}=y_{ji}$. The conditional law
of the interior arrays is
\begin{equation}\label{grid:law}
 \dd\nu_{a,z}(u)=
 \prod_{\substack{0\le j<2^k\\ i=0,1}}
 \left[
 \frac{\prod_{h=0}^{b-1}p_s(u_{ji,h},u_{ji,h+1})}{p_\tau(z_j,y_{ji})}
 \prod_{h=1}^{b-1}\dd\sigma(u_{ji,h})
 \right].
\end{equation}

Indeed, multiplying these factors by the law of the level $k+1$
vertices cancels all the denominators $p_\tau$ and gives exactly
the law of the fine grid. Symmetry of $p_s$ permits either orientation
of each block.

Let $\Phi(a,z,u)$ be a $C^1$ function of the fine grid in the order
just described and put $f(a,z)=\int\Phi(a,z,u)\,\dd\nu_{a,z}(u)$.
Fix $v_j\in T_{z_j}M$, $|v_j|\le1$. Denote by $\mathcal L_{ji}\Phi$
the derivative of the mean obtained by varying only the initial point
of block $(j,i)$ in direction $v_j$. In this derivative the parameters
of $\Phi$ and all the other block laws are fixed. Denote by
$\mathcal V_{ji}\Phi$ the derivative acting on the interior vertices
of this block along the vectors of \eqref{grid:derivative} starting
with $v_j$. Put
\begin{align*}
 D_j(u;v_j)&=\partial_{z_j,v_j}\Phi+
             \mathcal V_{j0}\Phi+\mathcal V_{j1}\Phi,\\
 e_{ji}&=\int\mathcal V_{ji}\Phi\,\dd\nu_{a,z}-\mathcal L_{ji}\Phi
        =\int\Phi S_{ji}\,\dd\nu_{a,z},
\end{align*}
where $S_{ji}$ is $S_\pi$ for that block. The last equality follows
by applying \eqref{grid:derivative} with all the other interior arrays
fixed, then integrating in them. To differentiate the full mean,
temporarily distinguish the explicit midpoint argument of $\Phi$ and
the two initial point arguments of the block laws. Along the diagonal
the chain rule gives exactly one derivative of $\Phi$ and the two
terms $\mathcal L_{ji}\Phi$. Hence
\begin{equation}\label{grid:split}
 \partial_{z_j,v_j}f=\int D_j(u;v_j)\,\dd\nu_{a,z}-e_{j0}-e_{j1}.
\end{equation}

Suppose $\int S_{ji}^2\,\dd\nu_{a,z}\le M'$ for every block and
every allowed initial direction. Under \eqref{grid:law} the errors
$S_{ji}$ are independent and centered. Discarding the ones of norm
zero and normalizing the rest gives an orthonormal system. Applying
Bessel's inequality to $\Phi-c$ for $c\in\R$ gives
\[
 \sum_{j,i}|e_{ji}|^2\le M'\int(\Phi-c)^2\,\dd\nu_{a,z}.
\]
In particular there is no factor proportional to the number of
cells. We shall choose one direction for each midpoint.

On $G_k$ of \eqref{eq:good} each $|z_j-y_{ji}|^2\le9q^k$. For all
large $k$, both $9q^k$ and $\tau=t/2$ are at most $\delta$ in
Proposition~\ref{grid:mesh}. For each such $k$, take $l$ sufficiently
large for that proposition, so $m$ there equals $2^{l+1}-2$.
With $M'=C(\tau+81q^{2k}/\tau)$ we have
$tM'\le C(T^2/2+162)q^{2k}$ since $t=Tq^{4k}$. Choose $v_j$ in
the direction of $\nabla_{z_j}f$ of norm one when the gradient is
nonzero and take zero otherwise. Applying Jensen's inequality to
\eqref{grid:split} yields on $G_k$
\begin{equation}\label{grid:action}
 t\sum_j|\nabla_{z_j}f|^2
 \le 2t\int\sum_j |D_j(u;v_j)|^2\,\dd\nu_{a,z}
        +2K q^{2k}\int(\Phi-c)^2\,\dd\nu_{a,z}.
\end{equation}
Here $K$ is fixed before $k$ is chosen. The lower bound on $l$ for
each $k$ is independent of $\Phi,c$ and of the configuration. For a
test on the fine grid the last integral is a version of
$P_{k+1}[(\Phi-c)^2]$ by \eqref{grid:law}.

\subsection{Comparison with the tents}\label{source:5.2}
Write $J=g(X^{(r)})$ with $X^{(r)}$ the array of interior vertices at
level $r$. For $m\ge r$, let $\Pi_{mr}$ select the entries with indices
$i2^{m-r}$, $1\le i<2^r$. Put $g_m=g\circ\Pi_{mr}-\E J$. Then
\begin{equation}\label{grid:lift}
 g_m(X^{(m)})=F,\qquad
 |\dd g_m[h]|=|\dd g[\Pi_{mr}h]|\le B_J\max_i |h_i|.
\end{equation}
Indeed $B_J$ can be taken to be the supremum of the norm of the
original differential for the maximum norm on arrays, over the
compact product of spheres. It is independent of $m$. For an empty
array the differential is zero.

Use \eqref{grid:action} with $m=k+l+2\ge r$, $\Phi$ the function
$g_m$ in the order of \eqref{grid:law}, and $c=0$. This is valid also
when $r\le k+1$, in which case the extra vertices are ignored.
The mean $f$ equals $f_{k+1}$ pointwise on the product of spheres by
continuity and full support. The derivative $D_j$ acts on the array
whose midpoint component is $v_j$, whose interior components in
the adjacent halves are the carried vectors, and whose remaining
components are zero.
For a frame $W$ let
\[
 L_k(W)=\frac{t_k}{4}\sum_{j,\alpha}
       |\dd J[W\lambda_{kj}e_\alpha]|^2,\qquad
 \E L_k(U)=\mathcal T_k(J).
\]
Let $C_m$ be the event that some chord of level $m$ has length at
least $R$. On $C_m^c$ the cutoff is one on the whole fine grid. The
polygonal frame $U^{[m]}$ at the midpoint is an isometry onto
$T_{z_j}M$, so write $v_j=U^{[m]}_{(j+1/2)t}\xi_j$ with $|\xi_j|\le1$.
On the right half the transport uses the successive forward
reflections, and on the left it uses their inverses, since each
reflection is an involution symmetric in the two endpoints. The
product of the successive ratios of remaining times after $h$ steps
away from the midpoint equals $(b-h)/b$. Thus at every fine vertex
the moving array is exactly $U^{[m]}\lambda_{kj}\xi_j$. Applying
\eqref{grid:lift} gives $D_j=\dd J[U^{[m]}\lambda_{kj}\xi_j]$.
On $C_m$ all entries of the moving array still have norm at most one,
so $|D_j|\le B_J$. By Cauchy--Schwarz in the coordinate vectors and
$t2^k=T$, for all choices of the directions,
\begin{equation}\label{grid:polygon}
 t\sum_j |D_j|^2\le 4L_k(U^{[m]})+T B_J^2\ind_{C_m}=:A_m .
\end{equation}

The right side depends only on the fine grid. Using \eqref{grid:law}
in \eqref{grid:polygon} bounds the first integral in
\eqref{grid:action}, including its factor $t$, by $P_{k+1}A_m$.
The bound holds simultaneously for all choices at the given old
vertices and midpoints. Thus we can apply it to the gradient
directions without making any choices on the random interior arrays.
Almost surely $C_m$ eventually fails, by uniform continuity.
The convergence of $U^{[m]}$ at the fixed observation times gives
$D_0^{U^{[m]}}J\to D_0J$ in the velocity space almost surely by
\eqref{eq:pin}. The frame norms are at most one and the test has
bounded first derivatives on the product of spheres. Thus the
velocity norms are bounded uniformly in $m$ by a deterministic
constant. By \eqref{grid:bessel} and dominated convergence,
\[
 \E P_{k+1}A_m=\E A_m\longrightarrow 4\mathcal T_k(J).
\]
Integrate \eqref{grid:action} over $G_k$ and let $l\to\infty$.
The result is
\[
 \int_{G_k}t_k\sum_j|\nabla_{z_j}f_{k+1}|^2\,\dd\mu
 \le 8\mathcal T_k(J)+2K q^{2k}N .
\]
This implies \eqref{grid:midpoint} since $q^{2k}\le q^k$.

\subsection{The unrestricted estimate on a fixed grid}\label{source:5.3}
For \eqref{grid:fixed} take $t=t_k\le1$.
Fix $1\le p<2^k$ and subdivide every whole edge
into $b=2^{l+1}$ steps, with $m=k+l+1\ge r$. Reverse only the edge
immediately to the left of $a_p$. Now both its adjacent edges start
at $a_p$ and all terminal vertices remain fixed when $a_p$ varies.
By the subdivision law the conditional measure $\nu_a$ given the old
vertices is the product of the oriented block laws. For $\Phi$ equal
to $g_m$ in this order, $f_k(a)=\int\Phi\,\dd\nu_a$ everywhere on
the old product of spheres, by continuity and full support.

Differentiate this identity in the unit gradient direction, using
zero at a zero gradient. As in \eqref{grid:split} let $D_p$ be the
sum of the explicit vertex derivative and the two internal transport
derivatives. The two errors $e_-,e_+$ satisfy
$|e_\pm|^2\le M_t\int\Phi^2\,\dd\nu_a$ by Proposition~\ref{grid:mesh}
for all large $l$, uniformly over \emph{all} endpoints. Consequently
\[
 |\nabla_{a_p}f_k|^2
 =\left|\int D_p\,\dd\nu_a-e_--e_+\right|^2
 \le2\int|D_p|^2\,\dd\nu_a+8M_t\int\Phi^2\,\dd\nu_a .
\]
For $\eta_p(s)=(1-|s-pt|/t)_+$ the same multiplication of time
ratios on the two adjacent edges gives, off $C_m$,
$D_p=\dd J[U^{[m]}\eta_p\xi]$ with $|\xi|\le1$. Since
$\int_0^T|\dot\eta_p|^2\,\dd s=2/t$, pairing against the velocity,
and using \eqref{grid:lift} on $C_m$, gives
\[
 |D_p|^2\le (2/t)\|D_0^{U^{[m]}}J\|_2^2+B_J^2\ind_{C_m}.
\]
Integrate first in the conditional law and then in the old vertices.
The integral of $\Phi^2$ is $N$. Dominated convergence as above gives
$\E|\nabla_{a_p} f_k|^2\le 4\cE(J)/t+8M_t N$. Summing over the
vertices proves \eqref{grid:fixed} with $2^k(4/t+8M_t)$ for every $r$.
This proves Proposition~\ref{grid:slopes}.\qed

\appendix
\renewcommand{\thetheorem}{\Alph{section}.\arabic{theorem}}
\renewcommand{\thesubsection}{\Alph{section}.\arabic{subsection}}

\section{Heat kernel estimates}\label{sec:heat}\label{source:A}

Write $\theta=d_M(x,y)/R$, $v=(1+\cos\theta)/2$,
$p_t(x,y)=\mathsf p_t(v)$ and $b_t=\log\mathsf p_t$. We use
\begin{equation}\label{heat:scaled}
 L_t(v)=\frac{t}{2R^2}b_t'(v),\qquad
 t\,\partial_{x,w}\log p_t(x,y)=L_t(v)\ip{w}{y},\quad w\perp x .
\end{equation}
We collect the bounds for $0<t\le1$. By Nowak, Sj\"ogren and
Szarek~\cite[Theorem~1]{NSS}, with time $t/(2R^2)$ on the unit
sphere and the fixed area factor included in the constants,
\begin{equation}\label{heat:NSS}
 p_t(x,y)\asymp t^{-n/2}(t+\pi-\theta)^{-(n-1)/2}
              \exp[-R^2\theta^2/(2t)] .
\end{equation}
In particular, with $r=|x-y|$,
\begin{equation}\label{heat:gauss}
 c t^{-n/2}e^{-d_*(x,y)^2/(2t)}\le p_t(x,y)
        \le C t^{-n/2}e^{-r^2/(4t)} .
\end{equation}
For the upper bound the factor of order $t^{-(n-1)/2}$ near the antipode
is absorbed by the Gaussian since $r$ is bounded below there.
Integration over annuli of width $\sqrt t$, using
$\sigma\{y:|x-y|\le r\}\le C r^n$, gives
\begin{equation}\label{heat:mom}
 \sup_x\int_M e^{|x-y|^2/(8t)}p_t(x,y)\,\dd\sigma(y)\le C .
\end{equation}

For the global derivative bounds we use the dimension recurrence
\cite[(1)]{NSS}. In unit radius and ordinary area, writing $K_h^d$
for the kernel of $\Delta$ in dimension $d$, it reads
$\partial_v K_h^d=4\pi e^{-dh}K_h^{d+2}$.
Apply this once and twice, with $h=t/(2R^2)$, and divide by $K_h^n$.
By \eqref{heat:NSS}, for $i=1,2$ the ratios
$|\partial_v^i\mathsf p_t|/\mathsf p_t$ are at most
$C[t(t+\pi-\theta)]^{-i}$. Consequently
\begin{equation}\label{heat:global}
 \sqrt v\,|L_t(v)|\le C,\qquad |L_t(v)|\le C/t,\qquad
 |L_t'(v)|\le C/t^3 .
\end{equation}
Here $\sqrt v=\sin((\pi-\theta)/2)$, and endpoint derivatives are
understood by continuity.

On the smaller range $1/2\le v\le1$ we need the more precise bounds
\begin{equation}\label{heat:near}
 |L_t(v)-1|\le C(t+1-v),\qquad |L_t'(v)|\le C .
\end{equation}
For $\theta\le\pi/2$, the strong heat kernel asymptotics
\cite[Theorem~1.1]{Ludewig} give
\[
 p_t=t^{-n/2}\exp[-R^2\theta^2/(2t)]\,a_t(\theta)
\]
with $a_t$ uniformly positive and bounded in $C^4$ in signed
geodesic angle. This follows from the positive leading coefficient
away from the cut locus, with compactness for times bounded away from
zero. The even function $\log a_t$ has two uniformly bounded
$v$-derivatives. Indeed the first is obtained by applying
$-2(\sin\theta)^{-1}\partial_\theta$. For the second, the numerator
$g''\sin\theta-g'\cos\theta$ for $g=\log a_t$ is $O(\theta^3)$
by evenness and the $C^4$ bound. Differentiating the Gaussian gives
$\theta/\sin\theta$ in $L_t$. This function equals $1+O(1-v)$
and has bounded $v$-derivative. This proves \eqref{heat:near}.

\section{The restricted midpoint law}\label{sec:lens}\label{source:B}

\begin{proof}[Proof of Lemma~\ref{lem:lens}]
Write $a=q^k$ and $t=t_k=Ta^4$. Given the old vertices, the
midpoints have independent laws, one for each old edge $(x,y)$,
\[
 \nu_{xy}(\dd z)=\frac{p_{t/2}(x,z)p_{t/2}(z,y)}{p_t(x,y)}
                  \,\sigma(\dd z).
\]
This follows by taking the ratio of the two grid densities in
\eqref{eq:law}. When $d_*(x,y)^2\le a$, the restriction at this
edge is to the lens
$\Lambda_{xy}=\{z:d_*(x,z)^2\le9a,\ d_*(y,z)^2\le9a\}$.

Put $\kappa=(\pi/2)^2<4$. On $d_*(x,z)^2>9a$ equation
\eqref{heat:gauss} gives
\[
 \frac{p_{t/2}(x,z)}{p_t(x,y)}
 \le C\exp\left[-\left(\frac9{2\kappa}-\frac12\right)\frac a t\right].
\]
Integrate the other heat factor, interchange $x,y$ for the other
constraint, and sum over $2^k=a^{-4}$ edges. This gives
$1-p\le C a^{-4}\exp[-c/(Ta^3)]\le C a$ for large $k$.

We prove the variance bound on a single lens. Let $m=(x+y)/|x+y|$
and parametrize the hemisphere about $Rm$ by
\[
 z=Z(u)=u+\sqrt{R^2-|u|^2}\,m,\qquad u\in m^\perp,\quad |u|<R.
\]
For large $k$ the lens lies in $|u|\le C\sqrt a<R/2$ and the
origin is interior to its image. In fact $Rm$ lies halfway along
the short arc from $x$ to $y$ and its chord distance to either
endpoint is at most $|x-y|$. The functions
$h_\xi(u)=d_*(\xi,Z(u))^2$ for $\xi=x,y$ are convex because
$\ip{\xi}{m}>0$ and the square root is concave. Hence the projected
lens $\Omega$ is convex, and both the ordinary area Jacobian and the operator
norm of $\dd Z$ equal $R/\sqrt{R^2-|u|^2}\le2$.

Set $V(u)=d_M(x,Z(u))^2+d_M(y,Z(u))^2$. Each squared distance has
Hessian $2I$ at $x=y=Rm,\ u=0$. Smoothness near the diagonal and
rotation invariance imply $\nabla^2 V\ge2I$ on $\Omega$ for all
sufficiently large $k$. For the probability $\lambda$ proportional to
$e^{-V/t}\dd u$ on $\Omega$, the convex Neumann case of the
Brascamp--Lieb inequality \cite[Theorem~3.1(1), $N=\infty$]{KM}
therefore gives
\[
 \Var_\lambda f\le (t/2)\int_\Omega|\nabla f|^2\,\dd\lambda .
\]
To allow the intersection of the two caps, apply the smooth-domain
result to the sublevel sets at $9a$ of
$\varepsilon\log(e^{h_x/\varepsilon}+e^{h_y/\varepsilon})$.
For small $\varepsilon>0$ these are convex, compactly contained in
the chart and have smooth boundary since the level is above the
minimum. They exhaust the interior as $\varepsilon\downarrow0$.
The boundary has zero volume, so dominated convergence applies.

On this lens \eqref{heat:NSS} at time $t/2$ compares the product
of the two heat factors with $t^{-n}e^{-V/t}$ up to uniform positive
constants. Thus the normalized projected law has density bounded
above and below relative to $\lambda$. Using
$\Var f=\inf_b\int(f-b)^2$ and the bound on $\dd Z$ gives the desired
one-coordinate inequality with constant $Ct$. Restriction to $G_k$
preserves the product structure. Applying variance tensorization
now gives \eqref{lens:pi} with the same constant. In particular the
density comparison was made on each lens before taking products.
\end{proof}

\section{Integration of the one-step error}\label{sec:pair}\label{source:C}

\begin{lemma}\label{lem:pair}
Use the uniform subdivision of Proposition~\ref{grid:mesh} and the
notation of \eqref{grid:envelope}. Put $e=x$ if $t\ge\tau/3$ and
$e=z$ otherwise. Let $r=|x-z|$, $\rho=|X-y|$. For every
$0<\tau\le1$ and all sufficiently small mesh sizes $s$,
\[
 \int\left(r^2 J_{s,t}(e)+r^6+
             s^{-2}\ind_{\{r>R/6\}}\right)\dd\nu\le C_\tau s .
\]
If both $\tau$ and $\rho^2$ are sufficiently small, the right hand
side can be replaced by $Cs(\tau^2+\rho^4+s)$ uniformly in the step.
\end{lemma}

\begin{proof}
Let $a=\tau-s-t$. If $a>0$ the joint density of $x,z$ is
\[
              p_a(X,x)p_s(x,z)p_t(z,y)/p_\tau(X,y).
\]
When $e=x$ integrate out $z$. When $e=z$ integrate out $x$ in the
reversed bridge, for then $a\ge\tau/3$ if $s\le\tau/3$. For $a=0$
we are in the first case with $e=X$. Thus conditionally on $e$
the other vertex is one step of size $s$ towards a terminal point
$y'$ with time $u\ge\tau/3$ left after that step. The argument
uses the majorant in \eqref{grid:envelope}, which is independent
of the incoming tangent vector.

By \eqref{heat:scaled} and \eqref{heat:global}, $\log p_u(\cdot,y')$
has chord Lipschitz constant $L\le C/\tau^2$. Relative to a free
step from $e$ the density of the conditional step is at most
$e^{Lr}/\E_0 e^{-Lr}$ by the semigroup identity, where $\E_0$
denotes free expectation. By \eqref{heat:mom},
$\E_0r\le C\sqrt s$. We may require $CL\sqrt s\le1/2$ and
$L^2s\le1$, so that the denominator is at least $1/2$.
Using $Lr\le r^2/(16s)+4L^2s$ and \eqref{heat:mom} once more,
the conditional moment of $\exp(r^2/(16s))$ is uniformly bounded.
In particular the moments of orders $2,6,8$ are bounded by
$Cs,Cs^3,Cs^4$. Hence the conditional integral in the lemma
is at most $Cs(J_{s,t}(e)+s)$.

It remains to integrate $J_{s,t}(e)$. The time left from $e$ to $y$
is $u'=s+t$ or $t$, so $u'\le2t$. For an interior vertex set
$p=|y-e|$. From \eqref{heat:gauss},
\[
 \frac{p_{u'}(e,y)}{p_\tau(X,y)}
 \le C(\tau/u')^{n/2}\exp[-p^2/(4u')+2\rho^2/\tau].
\]
When $p^2\ge A=\tau+32\rho^2$, this is at most
$C\exp[-p^2/(16u')]$ since
$(\tau/u')^{n/2}\exp[-p^2/(8u')]$ is bounded. Multiply by
$p_{\tau-u'}(X,e)$ and integrate. On $p^2<A$ use $p^4\le A^2$.
On the complement use $p^4\exp[-p^2/(16u')]\le C(u')^2$.
It follows that
\[
 \int p^4\,\dd\nu\le C(\tau^2+\rho^4),\qquad
 \nu(p>R/6)\le C (u')^8\quad\text{if }A\le(R/6)^2 .
\]
In that case $t^{-6}\nu(p>R/6)\le C\tau^2$. For $e=X$ the same
bounds are immediate. This proves the short-time assertion.

For fixed $\tau$ and arbitrary endpoints the denominator
$p_\tau(X,y)$ has a positive lower bound. On $p>R/6$ the numerator
$p_{u'}(e,y)$ is at most $C(u')^6$ by \eqref{heat:gauss}. Thus
$\int J_{s,t}(e)\,\dd\nu\le C_\tau$ as asserted. If $e=X$ use
$t\ge\tau/3$ directly.
\end{proof}

\section{Polygonal and stochastic parallel translation}\label{sec:bridge}\label{source:D}

The proof with grids uses only finite distributions and products of
the reflections in \eqref{bridge:edge}. We verify here that the limit
is the frame used in \eqref{eq:diff}.

\subsection{Uniform convergence}\label{source:D.1}
For each column, compare consecutive levels $k,k+1$ at their common
vertices. Inside an old edge with endpoints $x,y$ and new midpoint
$z$, put $H_z=\Pi_{xy}\Pi_{zy}\Pi_{xz}$ and $z'=-\Pi_{xy}z$.
The isometry $-\Pi_{xy}$ exchanges $x$ and $y$ and preserves
the conditional midpoint law. Equivariance of the reflections gives
$H_{z'}=H_z^*$. Consequently
\[
 \ip{(H_z-I)v}{w}+\ip{(H_{z'}-I)v}{w}
       =-\ip{(H_z-I)v}{(H_z-I)w}.
\]
For a unit $v\perp x$, $|(H_z-I)v|\le C(|x-z|+|z-y|)^2$.
To see this, put $D=|x-z|+|z-y|$ and first assume $D<R$.
On each edge $(a,b)$ of the triangle the incoming vector $v'$ is
perpendicular to $a$. Thus $|\ip{a+b}{v'}|\le D$ and
$|\ip{a+b}{w}|\le2D$ for every unit $w\perp x$, while $|a+b|\ge R$.
Sum the three reflection increments against $w$. Since $(H_z-I)v$
is tangent at $x$, this proves the claim. For $D\ge R$ use isometry.

Let $C_j$ be the squared difference of the two transported unit
vectors at time $jt_k$. If their fine and coarse values are $v,w$
there, $C_{j+1}-C_j=-2\ip{(H_z-I)v}{w}$. Replace the cost by a
constant $a>0$ from the first time it reaches or exceeds $a$. Before
this time, averaging over $z,z'$ bounds the expected increase of the
stopped cost by $C\E D^4$ since all previous values are unchanged.
Afterwards the increase is zero. Each fine edge has fourth moment
$O(t_{k+1}^2)$ by \eqref{heat:mom} and the half-interval comparison
in Section~\ref{sec:exit}. Summation therefore gives
\[
 a\,\mu\{\max_j C_j\ge a\}\le C\,2^{-k}.
\]
Take $a=2^{-k/2}$. The Borel--Cantelli lemma gives an eventual
bound $2^{-k/4}$ for the maximal difference at common vertices.
By \eqref{heat:mom} and a union bound the maximal fine chord is
also at most $2^{-k/4}$ eventually. The extra step at a midpoint
changes a unit vector by at most $2|x-z|/R$ by reflection. These
bounds are summable, so the step frames converge uniformly almost
surely to an adapted tangent isometry $\widetilde U$. The largest
jump tends to zero, and linear interpolation in the ambient matrix
space proves continuity of the limit.

\subsection{Identification with the stochastic frame}\label{source:D.2}
The bridge is a continuous semimartingale on $[0,T]$
\cite[Theorem~2.8]{Guneysu}. Its law before any $S<T$ is absolutely
continuous with respect to Brownian motion. Thus
$\dd[X]_s=(I-X_sX_s^*/R^2)\,\dd s$, first before $T$ and then
on the closed interval by continuity. Let $V$ be a column of
$\widetilde U$. For a small step $\Delta=y-x$ and an incoming unit
tangent vector $v$, \eqref{bridge:edge} gives
\[
 \Pi_{xy}v-v=-R^{-2}x\ip{v}{\Delta}
             -(2R^2)^{-1}\Delta\ip{v}{\Delta}+O(|\Delta|^3).
\]
The sum of the remainders tends to zero in probability since the
maximum chord tends to zero and the sum of squared chords is bounded
in probability. The left-point sums in the first term converge to
the It\^o integral by uniform convergence of the bounded adapted
integrands and localization. In the second term one can replace the
incoming vectors by $V$ at the left endpoints with error bounded by
the uniform difference times the sum of squared chords. Weighted
quadratic variation then gives $\dd[X]_s V_s=V_s\,\dd s$.
Passing to the limit at dyadic times and using continuity yields
\[
 \dd V_s=-R^{-2}X_s\ip{V_s}{\dd X_s}
             -(2R^2)^{-1}V_s\,\dd s .
\]
In particular $\sum_i\dd[V^i,X^i]_s=0$ by tangency. Thus the last
equation in Stratonovich form is
$\dd V_s=-R^{-2}X_s\ip{V_s}{\circ\dd X_s}$.
This is the equation for parallel translation on the sphere \cite{Hsu}, since
the tangent projection of $\circ\dd V_s$ vanishes and $V_s$ remains
tangent. Uniqueness gives
\begin{equation}\label{bridge:uniform}
 \widetilde U=U,\qquad
 \sup_{0\le s\le T}\|U^{[k]}_s-U_s\|_{\rm op}
      \longrightarrow0\quad\mu\text{-almost surely}.
\end{equation}

\section{Scope of the formal proof}\label{sec:formal}\label{source:E}

The Lean 4.19.0 proof uses the grid laws \eqref{eq:law} and the
dyadic limit of \eqref{bridge:edge}. With normalized area
(\texttt{roundSurface}) and $u=\ip{x}{y}/R^2$, \texttt{roundHeat}~is
\[
 \sum_{j\ge0}
 \left[\binom{n+j}{n}-\binom{n+j-2}{n}\right]
 e^{-tj(j+n-1)/(2R^2)} Z_j(u),
\]
where $Z_j$ is the zonal spherical function of degree $j$ with
$Z_j(1)=1$, and $\binom{k}{n}=0$ for $k<n$. The spherical harmonic addition theorem identifies
this with $p_t$ for normalized area. The predicate \texttt{IsBridge}
requires \eqref{eq:law} on every dyadic grid. These laws determine
the measure since the evaluations at dyadic times generate the
Borel $\sigma$-field of continuous loops. The gradient uses velocities
extended by zero off $(0,T]$, giving exactly \eqref{eq:kernel}.

For $n\ge2$, $R,T>0$, \texttt{PinnedApplication.sphere\_loop\_end\_to\_end}
chooses one constant for all base points. At each point it provides
the unique law, a frame with almost sure uniform polygonal convergence,
the bounded divergence on pinned velocities, closability, the zero-kernel
property, the $q^k$ exit estimate and the core and closed inequalities.
The uniform statement for arbitrary initial frames is
\texttt{sphere\_uniform\_poincare}. The sharper \eqref{eq:sharp} is
\texttt{sphere\_strict\_exit\_sharp}. The file \texttt{ClassicalForm.lean}
gives the inequality with the explicit kernel \eqref{eq:kernel}.
Lean proves its own kernel and variance estimates, uses \texttt{sphere\_zero\_kernel\_L2} for the zero modes
and controls the fixed grid by finitely many averages.

The use of \eqref{eq:weak} here is an alternative argument. The comparison with
spherical harmonics and the stochastic equation in
\ref{sec:bridge} are supplied in this paper. The formal
theorem uses the explicit spectral series and the polygonal limit.

\section*{Supplementary material and code availability}
\addcontentsline{toc}{section}{Supplementary material and code availability}

\noindent\textit{Supplementary file S1. Lean formalization.}
The Lean project is available in \texttt{anc/} and on
\href{https://github.com/HaitianLiang/SphereBridge-Lean/tree/a24ea0e33b2ca17dcf5735d7169113223433c93a}{GitHub}~\cite{LiangCode}.
It contains the proof described in \ref{sec:formal} and the inequality
with the explicit covariance kernel~\eqref{eq:kernel}.
With Lean~4.19.0 and the pinned version of Mathlib, run
\mbox{\texttt{lake exe cache get}} and then \mbox{\texttt{lake build}} in the project root.

\section*{Funding}
\addcontentsline{toc}{section}{Funding}

This research did not receive any specific grant from funding agencies
in the public, commercial, or not-for-profit sectors.

\section*{Declaration of generative AI use}
\addcontentsline{toc}{section}{Declaration of generative AI use}

AI generated most of the text of this manuscript. The author used
the Colombo autoresearch system and GPT-6.3 Astra to help develop
the proof, formalize it in Lean~4, and write the manuscript.
The author has checked and understood all parts of the work.

\end{document}